\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[letterpaper,hmargin=1.03in,top=.90in,bottom=.92in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{blueink}{HTML}{145985}
\usepackage[colorlinks,allcolors=blueink,breaklinks=true]{hyperref}
\hypersetup{pdftitle={The dimension of periods and semialgebraic volumes},pdfauthor={twinheterodox}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}
\newcommand{\G}{\mathbb G}
\newcommand{\qb}{\overline{\Q}}
\newcommand{\ra}{\R_{\mathrm{alg}}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\sll}{\mathfrak{sl}_2}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\PGL}{\mathrm{PGL}_2}

\newcommand{\Ad}{\mathrm{Ad}^0}
\newcommand{\F}{\mathcal F}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\vold}{\operatorname{vdeg}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\ac}{\operatorname{acl}_{\C}}

\newcommand{\mc}{\mathcal I}
\newcommand{\ab}{\mathcal B}
\newcommand{\vols}{\mathcal V}
\newcommand{\eq}[1]{\eqref{#1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\Large\bfseries The dimension of periods and semialgebraic volumes}
\author{twinheterodox\\[-1pt]\small Prepared with Codex}
\date{\small 13 December 2026 \quad$\cdot$\quad Research draft}
\begin{document}
\maketitle
\begin{abstract}
We prove that no semialgebraic subset of the plane defined over
the real algebraic numbers has area \(\pi^2\). More generally, using
OpenAI's period orbit theorem, we prove Viu-Sos's conjecture that
the least dimension of a semialgebraic set over the real algebraic
numbers with volume \(\pi^n\) is \(n+1\) for every integer \(n\geq1\).

For every \(m\geq2\), we prove that infinitely many volumes of
compact semialgebraic sets in \(\R^{m+1}\) are algebraically
independent over the field generated by all finite semialgebraic
volumes in \(\R^m\). We prove this even after adjoining all finite
iterated integrals of regular algebraic one-forms on smooth affine
curves over \(\qb\) between ordinary algebraic endpoints.

For Ramanujan's modular form \(\Delta\), we prove that all eleven
critical values belong to the field generated by twelve-dimensional
volumes and that two are algebraically independent over the
enlarged field for \(m=11\) exactly when their indices have opposite
parity. We show that only \(L(\Delta,11)\) is an effective period
and that its least volume dimension is twelve.
\end{abstract}

\section{Two ways to measure dimension}

How many dimensions do we need to realize a given number as a volume?
The unit disk \(x^2+y^2\leq 1\) has area \(\pi\), and its defining
inequality has integer coefficients. The interval \([0,\pi]\)
has length \(\pi\), but specifying its right endpoint already
requires the number we want to obtain.

Allowing arbitrary real endpoints would make every positive number
a length. We therefore allow only \emph{real algebraic coefficients}.
Write \(\qb\) for the algebraic numbers in \(\C\) and
\(\ra=\qb\cap\R\).

\paragraph{Periods and volumes.}
A real \emph{period} is the value of an absolutely convergent
integral of a rational function over a set described by polynomial
inequalities. Both the function and the inequalities have
coefficients in \(\ra\). We allow finite unions, intersections and
complements in describing the set and call such sets
\emph{semialgebraic}. A complex number is a period if its real and
imaginary parts are periods.

These are the \emph{effective periods} of Kontsevich and Zagier
\cite[\S1.1]{KZ}. They form a ring containing all algebraic
numbers and many familiar transcendental numbers. For instance,
\(\log 2=\int_1^2 dx/x\). For \(\pi\) we have two familiar formulas,
\[
 \pi=\iint_{x^2+y^2\leq1}1\,dx\,dy
     =\int_0^1\frac{4}{1+t^2}\,dt .
\]
The second integral uses one variable, but its integrand varies
with \(t\). To realize \(\pi\) as a length we would have to
integrate \(1\) over a semialgebraic subset of the line.
Every such set of finite length is a finite union of points and
bounded intervals with algebraic endpoints. Its length is therefore
algebraic. Since \(\pi\) is transcendental, the two dimensions
of the disk are necessary.

\paragraph{Volume degree.}
Every finite semialgebraic volume is a period, obtained by integrating
\(1\). Conversely, Viu-Sos \cite[Theorem 1.1]{semi} proved that every
positive period given by an integral in \(d\) variables is the volume
of a compact semialgebraic set in at most \(d+1\) dimensions.
Following Wan \cite[\S\S1--3]{Wan}, we take the least possible
dimension as a measure of the complexity of the number.

Write \(\vols_m\) for the finite \(m\)-dimensional volumes of
semialgebraic subsets of \(\R^m\). For \(x>0\) define its
\emph{volume degree} \(\vold(x)\) to be the least positive \(m\)
with \(x\in\vols_m\), or infinity if there is no such \(m\)
\cite[Definition 3.1]{Wan}.

\paragraph{From \(\pi\) to \(\pi^2\).}
Like \(\pi\), the number \(\pi^2\) is transcendental, so it
cannot be a length. Wan \cite[Example 3.3]{Wan} gave a solid of
volume \(\pi^2\). We can obtain such a solid directly by squaring
the one-variable integral for \(\pi\).

Put \(f(t)=4/(1+t^2)\) and take the solid of height \(f(x)f(y)\)
over the unit square,
\[
 0\leq x,y\leq1,\qquad 0\leq z,\qquad z(1+x^2)(1+y^2)\leq16 .
\]
Its volume is
\[
 \int_0^1\!\int_0^1 f(x)f(y)\,dx\,dy
   =\left(\int_0^1 f(t)\,dt\right)^2=\pi^2 .
\]
Thus \(2\leq\vold(\pi^2)\leq3\). \emph{Even for \(\pi^2\) the
minimum dimension was an open problem.} In his 2015 thesis,
Viu-Sos \cite[p.~70]{VS} explicitly asked whether a semialgebraic
plane region could have area \(\pi^2\).

We use OpenAI's period orbit theorem \cite[Theorem~7.3]{OA} to
prove that no such region exists. This answers Wan's request
for an explicit period of degree at least three \cite[Problem 1]{Wan}.
More generally, we prove the formula conjectured by Viu-Sos
\cite[Definition IV.1.1 and Conjecture IV.1.2]{VS} for compact sets.
Our lower bound also applies to unbounded sets of finite volume.

\begin{theorem}\label{th:pi}
For every integer \(n\geq1\), \(\vold(\pi^n)=n+1\).
A compact set attains the minimum.
\end{theorem}

For the upper bound take the region of height \(\prod_{j=1}^n f(x_j)\) over the
unit cube in \(\R^n\). For the lower bound we must exclude every
semialgebraic set of volume \(\pi^n\) in \(\R^n\). A set in fewer
coordinates would give one in \(\R^n\) by taking its product with
a unit cube.

\subsection*{What can we calculate from areas?}

Squaring the area of the unit disk gives \(\pi^2\). Can we
calculate the volume of \emph{every} semialgebraic solid from
semialgebraic areas by algebraic operations?

We prove that there are infinitely many compact semialgebraic
solids whose volumes are algebraically independent over the field
generated by all finite semialgebraic areas. Even if we knew every
such area and the volumes of all but one of these solids, we could
not recover the missing volume by algebraic operations. The same
phenomenon occurs each time we add a coordinate.

\paragraph{The field generated by volumes.}
We allow the four field operations and all complex roots of nonzero
polynomials whose coefficients we have already obtained. Each
calculation uses only finitely many volumes. Write \(\ac(E)\) for
the field of complex numbers algebraic over \(E\subseteq\C\). Put
\[
 P_d=\ac\big(\qb(\vols_{d+1})\big)\quad(d\geq1),\qquad
 P_1\subseteq P_2\subseteq P_3\subseteq\cdots .
\]
Why the shift by one? Vertical slicing reduces an area to an
integral in one variable and a solid's volume to an integral in
two. We index \(P_d\) by the number of variables left after slicing.
Thus \(P_1\) comes from areas and \(P_2\) from volumes of solids.
The inclusions follow by taking products with the unit interval.
Proposition~\ref{prop:vols} identifies \(P_d\) with the algebraic
closure in \(\C\) of the field generated by periods of varieties
of dimension at most \(d\).

\paragraph{Allowing iterated integrals.}
There is another way to introduce more variables while staying
on a single curve. As we move along a path, we can use the
integral accumulated so far as a factor in a second integral.
For \(f(t)=4/(1+t^2)\) this gives
\[
 \int_0^1\left(\int_0^t f(u)\,du\right)f(t)\,dt
     =\int_{0<u<t<1} f(u)f(t)\,du\,dt=\frac{\pi^2}{2}.
\]
Symmetry gives half the integral over the square. With two
different factors, their separate integrals determine the sum
over the two triangles by multiplication. The two contributions
can now differ. We allow ourselves to use each one separately.

For the general definition, take a piecewise \(C^1\) path
\(\gamma:[0,1]\to C(\C)\) on a smooth affine curve \(C\) over \(\qb\),
with ordinary algebraic endpoints, possibly equal. Take regular
algebraic one-forms \(\omega_1,\ldots,\omega_r\) on \(C\) over \(\qb\).
Write \(\gamma^*\omega_j=h_j(t)\,dt\) for the form along the path.
The \emph{iterated integral} is
\[
       \int_{0<t_1<\cdots<t_r<1}
           h_1(t_1)\cdots h_r(t_r)\,dt_1\cdots dt_r .
\]
In the example the curve is the affine line with \(i\) and \(-i\)
removed, so \(4\,dt/(1+t^2)\) is regular on it. The path runs from
zero to one and we use the same form twice.

Let \(\mc\) consist of all these integrals, with no bound on
the finite length \(r\), and put
\[
                    \F_d=\ac\big(P_d(\mc)\big).
\]
Krisman \cite[\S1]{Krisman} studies lacunary series over a field
of curve integrals. Here we ask what happens when we increase the
dimension of the volumes and keep the same collection \(\mc\) of
curve integrals. We call a family \emph{algebraically independent}
over \(\F_d\) if no nonzero polynomial over \(\F_d\) vanishes on
any finite list of distinct members.

\begin{theorem}\label{th:tower}
For each integer \(d\geq1\), infinitely many volumes of compact
semialgebraic sets in \(\R^{d+2}\) are algebraically independent
over \(\F_d\). Each has volume degree exactly \(d+2\). In particular,
\(\trdeg_{\F_d}\F_{d+1}=\infty\).
\end{theorem}

\subsection*{Two consecutive critical values}

Can we exhibit a volume for which algebraic operations save no
coordinates? Can a single division give a number that cannot be
a volume in any dimension? Two consecutive values of the same \(L\)-function answer
both questions.

Ramanujan's modular form \(\Delta\) has the expansion
\[
 \Delta(z)=q\prod_{m\geq1}(1-q^m)^{24}
   =\sum_{m\geq1}\tau(m)q^m=q-24q^2+252q^3+\cdots,
 \qquad q=e^{2\pi i z},\quad \operatorname{Im}z>0.
\]
The coefficients \(\tau(m)\) define
\(L(\Delta,s)=\sum_{m\geq1}\tau(m)m^{-s}\) for \(\operatorname{Re}s\)
sufficiently large. We use its analytic continuation at the eleven
critical integers \(1,\ldots,11\).

Write \(L_s=L(\Delta,s)\). We construct compact semialgebraic
sets in twelve dimensions with volumes \(L_{11}\) and \(\pi L_{10}\).

\smallskip\noindent
\emph{The first volume requires all twelve coordinates.}
We prove that no algebraic calculation with eleven-dimensional
volumes can produce \(L_{11}\), even with the help of the
iterated integrals in \(\mc\).

\smallskip\noindent
\emph{Dividing the second volume by the area of the unit disk
gives \(L_{10}\).} We prove that this quotient cannot itself be
a semialgebraic volume in any dimension.

Kontsevich and Zagier \cite[\S3.4]{KZ} place the critical values
in the extended period ring obtained by inverting \(\pi\).
We determine exactly how many factors of \(\pi\) each value needs
to become a volume. We also determine all the algebraic relations
among the eleven values over \(\F_{10}\), the field obtained from
eleven-dimensional volumes and the iterated integrals above by
allowing algebraic operations.

\begin{theorem}\label{th:delta}
Let \(s,a\) be integers with \(1\leq s\leq11\), and put \(b=s+a\).
If \(b<11\), then \(\pi^a L_s\) is not an effective
Kontsevich--Zagier period. If \(b\geq11\), then
\[
                   \vold\big(\pi^a L_s\big)=b+1
\]
and a compact set attains the minimum.

Each \(L_s\) belongs to \(P_{11}\) and is transcendental over
\(\F_{10}\). Two distinct values \(L_s,L_t\) are algebraically
independent over \(\F_{10}\) if and only if \(s\) and \(t\) have
opposite parity. Over \(\F_{10}\) the eleven values together have
transcendence degree two. The four entries of the period matrix
of \(\Delta\) described in Section~\ref{sec:examples} have
transcendence degree three over the same field.
\end{theorem}

Thus the least integer \(a\) for which \(\pi^a L(\Delta,s)\) is a
volume is \(11-s\). The eleven numbers
\[
 L(\Delta,11),\quad \pi L(\Delta,10),\quad \ldots,\quad
 \pi^{10}L(\Delta,1)
\]
all require exactly twelve dimensions. Each further factor of
\(\pi\) costs one more dimension, just as in Theorem~\ref{th:pi}.

The parity distinction is already visible in the classical
period polynomial \cite[(6.3)]{Brown}. For example,
\[
       \pi^2 L_9=\frac{691}{72}L_{11},\qquad
       \pi^2 L_8=\frac{75}{8}L_{10}.
\]
In general, the scaled values \(\pi^{11-s}L_s\) of each parity
are positive rational multiples of one another. Since \(\pi\in P_1\),
one value of each parity generates all eleven over \(\F_{10}\).
The task is to prove that the two generators are algebraically
independent. Section~\ref{sec:examples} identifies \(L_{11}\) and
\(\pi L_{10}\), up to nonzero algebraic factors, with the two
entries of a single column of a \(2\times2\) matrix of periods.

We can now compare the two questions. In the last column we
minimize the largest dimension of any volume used in the
calculation. Lengths alone can produce only algebraic numbers.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lcc@{}}
\hline
Number & Least dimension as a volume & Least dimension with algebraic operations\\
\hline
\(\pi^2\) & \(3\) & \(2\)\\
\(L(\Delta,11)\) & \(12\) & \(12\)\\
\(L(\Delta,10)\) & No such dimension & \(12\)\\
\hline
\end{tabular}
\end{center}

\subsection*{Why \(\pi^2\) cannot be an area}

We return to the area question to explain how a restriction on
dimension can rule out an equality of numbers. The argument uses
cohomology of algebraic varieties and linear algebraic groups.
The later applications also use Galois representations of modular
forms.

Vertical slicing expresses the area of a plane region as the
integral of its slice length. For a semialgebraic region the
endpoints of the slices trace arcs of algebraic curves.
Section~\ref{sec:volume} makes this precise even for unbounded regions
of finite area. Thus a region of area \(\pi^2\) would give an equality
\[
                  \pi^2=a_1p_1+\cdots+a_rp_r
\]
with curve periods \(p_j\) and algebraic coefficients \(a_j\).

The left side is the \emph{square} of a curve period, since
\(\pi=\int_0^1 f(t)\,dt\). Slicing gives a \emph{linear combination}
on the right. The difference in degree alone cannot rule out a
numerical coincidence. OpenAI's period orbit theorem
\cite[Theorem 7.3]{OA} turns the proposed equality of numbers
into an identity of functions on an algebraic group. We use this theorem
for all the arithmetic lower bounds and independence results.
The geometric comparison and explicit constructions hold independently.

For a smooth affine curve \(C\) over \(\qb\) with a finite set
\(S\) of marked algebraic points, write
\(M_{C,S}=(\int_{\gamma_i}\omega_j)_{i,j}\) for the \emph{period
matrix} of \(H^1(C,S)\). Its rows correspond to a rational basis
of relative homology and its columns to an algebraic de Rham basis.
Expanding the paths and forms supplied by slicing in these bases,
we can take each \(p_j\) to be a matrix entry. The arithmetic
of the curves determines how the group acts on the rows.

Two examples show what we need from these matrices. The first
shows which differentials slicing can produce. The second shows
how a change of path affects a period and supplies the entry
\(2\pi i\) we need for the left side.

\smallskip\noindent
\emph{Example 1. Area inside a cubic oval.}
Consider the region
\[
           0\leq x\leq1,\qquad y^2\leq x-x^3 .
\]
Let \(\gamma\) traverse the oval of the affine curve
\(E\colon y^2=x-x^3\) clockwise. The upper branch runs from left
to right and the lower one returns, so integrating \(y\,dx\) along
\(\gamma\) adds up the slice lengths.

Complete \(\gamma\) to a homology basis and take the standard
de Rham basis \(\omega=dx/y,\ \eta=x\,dx/y\)
\cite[\S6.2]{BD}. Write \(M_E\) for the resulting period matrix.
Since \(y\,dx=\tfrac25\bigl(\eta+d(xy)\bigr)\), the area is
\[
              \int_\gamma y\,dx=\frac25\int_\gamma\eta
                               =\frac25(M_E)_{12}.
\]
On the projective completion, \(\omega\) spans the holomorphic
differentials. The area uses the \emph{other} column.
Its differential \(\eta\) has a double pole at infinity, so a
bound for areas must allow the full \(H^1_{\dR}(E)\).
A matrix \(g_E\) acting on the rows gives the linear function
\(g_E\mapsto\tfrac25(g_E M_E)_{12}\).

\smallskip\noindent
\emph{Example 2. The logarithm as a relative period.}
The region \(1\leq x\leq2,\ 0\leq y\leq1/x\) has area
\(\int_1^2 dx/x=\log 2\). Here the path has a boundary, so we use
\(H^1(\G_m,\{1,2\})\). Take the segment \(\gamma\) from \(1\)
to \(2\) and the positive unit circle \(\delta\) based at \(1\).
The form \(dx\), exact on \(\G_m\), records the difference of the
endpoints. With columns \(dx\) and \(dx/x\) we obtain
\cite[Example 1.1]{BD}
\[
 M=\begin{pmatrix}
 \int_\gamma dx & \int_\gamma dx/x\\
 \int_\delta dx & \int_\delta dx/x
 \end{pmatrix}
 =\begin{pmatrix}1&\log 2\\0&2\pi i\end{pmatrix}.
\]
Here we can see the arithmetic action on the rows explicitly.
Winding \(k\) times around zero before following the segment
replaces \(\gamma\) by \(\gamma+k\delta\) and \(\log 2\) by
\(\log 2+2k\pi i\).

To detect the winding number modulo \(N=2^m\), lift the path
through \(z\mapsto z^N\) starting at \(1\)
\cite[\S2.9 and Proposition 14.2]{Deligne}. The lift ends at
\(\zeta^k\alpha\), where \(\zeta=e^{2\pi i/N}\) and
\(\alpha=2^{1/N}>0\). A Galois automorphism sending \(\zeta\)
to \(\zeta^a\) and \(\alpha\) to \(\zeta^b\alpha\) thus sends
\(k\) to \(ak+b\) modulo \(N\). Passing to the inverse limit gives
the action on \(2\)-adic relative homology
\[
             \gamma\longmapsto\gamma+b\delta,\qquad
             \delta\longmapsto a\delta .
\]
On relative cohomology the action is the inverse transpose.

\smallskip\noindent
\emph{Return to the area problem.}
Form the block diagonal matrix \(\mathcal M\) from the period
matrices supplying the \(p_j\) and the matrix of Example~2, which
supplies \(2\pi i\). Choose a common number field \(K\) of
definition for the curves and marked points. We let
\(\operatorname{Gal}(\qb/K)\) act on the direct sum of their
\(2\)-adic cohomology groups, so that the \emph{same} Galois
element acts on every summand.

OpenAI's theorem shows that in Betti coordinates the identity
component of the Zariski closure of this image is defined over
\(\Q\). We can therefore use the resulting group \(G\) over
\(\C\) to form the orbit of \(\mathcal M\) under left multiplication.
On the logarithm block the inverse transpose in Example~2 gives
the upper triangular action
\[
 \begin{pmatrix}1&u(g)\\0&v(g)\end{pmatrix}M
   =\begin{pmatrix}1&\log 2+2\pi i u(g)\\0&2\pi i v(g)\end{pmatrix}.
\]
The theorem asserts that every polynomial with algebraic coefficients
vanishing at \(\mathcal M\) vanishes on its entire orbit.
Write \(p_j(g)\) for the entry of \(g\mathcal M\) corresponding
to \(p_j\). Since the circle entry \(2\pi i\) becomes
\(2\pi i\,v(g)\), the proposed area identity would give
\[
          \pi^2 v(g)^2=a_1p_1(g)+\cdots+a_rp_r(g)
          \qquad\text{for every }g\in G(\C).
\]
At \(g=1\) we recover the original numerical equality. Varying
\(g\) now lets us compare representations. Right translation
\(g\mapsto gh\) multiplies the left side by \(v(h)^2\).
Each term on the right is a matrix coefficient of a curve
representation, as in Example~1. Hence the character \(v^2\)
would have to occur as a subquotient of a direct sum of these
representations (Lemma~\ref{lem:linear}).

This is impossible by Hodge--Tate weights. The circle character
\(v\) has weight \(1\), so \(v^2\) has weight \(2\). The relative
\(H^1\) of a curve has weights only in \(\{0,1\}\), and passing
to a subquotient cannot introduce a new weight.
Thus \(\pi^2\) cannot be a linear combination of semialgebraic
areas with algebraic coefficients, let alone a single such area.

\subsection*{The two dimension bounds in general}

\paragraph{From volumes to matrices.}
In the area argument the marked points specified where a path
could end. In higher dimensions we specify a divisor on which
the boundary of a chain may lie.

Take a smooth quasi-projective variety \(X\) over a number
field, of dimension at most \(d\). Let \(D\) be empty or a strict
normal crossings divisor, so locally its branches are distinct coordinate
hyperplanes. For each embedding into \(\C\) and each degree \(j\),
put \(U=H^j(X,D)\). The comparison matrix
\[
 M_U\colon U_{\dR}\otimes\C\longrightarrow U_B\otimes\C
\]
uses the same convention as for curves, with an algebraic de Rham
basis for the columns and a rational basis of relative homology
for the rows. Using the dual basis for Betti cohomology gives
\(M_U=c_U^{-1}\) in the convention of \cite{OA}. For
the integral of \(f\), take \(X=\A^1\setminus\{i,-i\}\), \(D=\{0,1\}\)
and \(j=1\). Pairing the class of \(4\,dt/(1+t^2)\) with the relative
cycle \([0,1]\) gives \(\pi\).

Let \(\ab_d\) be the \(\qb\)-linear span of all these entries.
For the volume bound we take linear combinations, while for
algebraic calculations we form a field.
By Proposition~\ref{prop:vols},
\[
 \ab_d=\operatorname{span}_{\qb}\vols_{d+1},\qquad
 P_d=\ac\big(\qb(\ab_d)\big)\quad(d\geq1).
\]
The first identity holds also for \(d=0\), when both sides are
\(\qb\). It requires a dimension bound in each direction. Slicing
saves a coordinate. Conversely, even when the cohomological degree
\(j\) exceeds \(d\), we can express each entry as a linear
combination of compact volumes in \(d+1\) coordinates.

Section~\ref{sec:input} verifies the hypotheses of the orbit theorem
for these pairs. We can now use the same group action to answer
two different questions.

\paragraph{Can a number be a single volume?}
To exclude a volume in \(\R^{d+1}\), it suffices to show that
the number lies outside the \emph{linear span} \(\ab_d\).
The Hodge--Tate weights of the cohomology groups defining \(\ab_d\)
lie in \([0,d]\). Lemma~\ref{lem:linear} shows that if a nonzero
period entry of an absolutely irreducible representation lies in
\(\ab_d\), all its weights must occur in that range. As in the area
argument, an identity on the orbit forces the representation on
the left to occur as a subquotient of copies of those on the right.
For \((2\pi i)^n\) the weight is \(n\), so \(\pi^n\notin\ab_{n-1}\).
This proves the lower bound in Theorem~\ref{th:pi}.

The same test explains the effect of division by \(\pi\).
Up to an algebraic factor, \(\pi L(\Delta,10)\) is a period of a
representation with weights \(0\) and \(11\). Dividing by \(\pi\)
shifts them to \(-1\) and \(10\). Increasing the dimension allows
larger weights, but it never allows a negative one.

\paragraph{Can we calculate it from other volumes?}
A bound on weights no longer suffices. Squaring \(\pi\) already
gives weight \(2\) using just an area. Instead, we look for
transformations that fix all the numbers used in a proposed
calculation but move the number we want to calculate.

Suppose a new period satisfies
a nonzero polynomial equation with coefficients rational in
lower-dimensional periods. Under any transformation fixing the
matrices that supply the coefficients, the new period must remain
among the finitely many roots of that polynomial. It therefore
suffices to vary the new period through infinitely many values
while keeping those matrices fixed.

The weights of infinitesimal transformations of the lower matrices
are \emph{differences} of weights, hence in \([-d,d]\) however many
matrices occur. Modular newforms of weight \(d+2\) without complex
multiplication (non-CM newforms) give
two-dimensional representations in dimension \(d+1\) with weights
\(0\) and \(d+1\). Their difference exceeds the bound. This leaves
a copy of \(\sll\) acting on each new factor even after we fix the
lower matrices (Lemma~\ref{lem:joint}).

We also have to fix the iterated integrals in the proposed relation.
Once we fix the ordinary cohomology of the curves, the remaining
action on the path matrices is upper triangular with ones on the
diagonal in suitable bases (Lemma~\ref{lem:paths}). Its Lie algebra
is solvable, so it has no quotient isomorphic to \(\sll\). This is
why fixing those matrices leaves the new actions available as well.

For \(\Delta\) at \(d=10\), the remaining group can send the column
containing the two scaled critical values to any nonzero vector in
\(\C^2\). A polynomial vanishing at all those vectors vanishes
identically. This gives algebraic independence. Proposition~\ref{prop:orbit}
passes from each finite collection of matrices to the full field
\(\F_d\). For Theorem~\ref{th:tower}, Section~\ref{sec:forms} uses
distinct primes to vary arbitrarily many modular factors
independently. Their periods are linear combinations of compact
volumes in \(d+2\) coordinates, so those volumes must themselves
contain an infinite algebraically independent family over \(\F_d\).

Voevodsky's dimension filtration \cite[\S3.4]{Voe} measures generation
by varieties of bounded dimension. The use of differences of weights
has a close precedent in Deligne's Lie algebra criterion for Hodge
structures built from curves \cite[Lemma 5]{Schnell}. Totaro
\cite[Corollary 4.2]{Totaro} applied that criterion to non-CM
structures with just two extreme Hodge types. We apply the test to
the arithmetic group of a finite collection of periods. The orbit
theorem then gives a conclusion about the numbers themselves. For
instance, in the weight-three example singled out by Totaro
\cite[p.~2]{Totaro}, Corollary~\ref{cor:line} shows that the ratio
of the two coordinates of the top Hodge line is transcendental
even over \(\F_1\).

\section{Slicing volumes and realizing periods}\label{sec:volume}

\begin{prop}\label{prop:vols}
For \(d\geq0\) the following spaces coincide.
\[
 \ab_d=\operatorname{span}_{\qb}\vols_{d+1}
      =\operatorname{span}_{\qb}\{\vol_{d+1}(K):K\subset\R^{d+1}
                    \text{ compact semialgebraic}\}.
\]
Any absolutely integrable semialgebraic function of \(d\) real variables
on a semialgebraic domain has integral in \(\ab_d\). In particular every
effective period belongs to some \(\ab_d\).
\end{prop}

\begin{proof}
For \(d=0\) these assertions reduce to the description of semialgebraic
subsets of a line as finite unions of points and intervals. Take \(d>0\).

\smallskip\noindent
\emph{Integration without increasing dimension.}
Let \(h\) be a real semialgebraic function with \(\int |h|<\infty\).
We explain the dimension count in the resolution argument of
\cite[\S12.2, proofs of Theorems 12.2.1 and 12.2.4]{HMS}, using the graph
so that \(h\) need not be rational. By semialgebraic cell decomposition,
we may discard a set of measure zero and work on finitely many open cells
of continuity. On each piece take the graph in \(\R^{d+1}\), with last
coordinate \(u\), and the form
\[
             \omega=u\,dx_1\wedge\cdots\wedge dx_d.
\]
The graph has Zariski closure of dimension \(d\) over \(\ra\), by the
dimension theorem for semialgebraic sets. On its top-dimensional
components the projection to the base is generically finite and
separable. Indeed a piece of dimension \(d\) has image of dimension
\(d\) by injectivity. Discard lower-dimensional parts, intersections
of components, the singular locus and the critical locus of the
projection. We have lost only null sets in the base. The remaining
pieces are oriented by projection. We can omit any component on which
\(\omega\) vanishes identically.

Take a projective closure and resolve over \(\ra\). Include in a
simultaneous embedded resolution on a smooth model the boundary at
infinity, the exceptional locus, the zeros and poles of the pulled-back
form and of all nonzero rational functions used in describing the graph
pieces by signs. Thus off a strict normal crossings divisor the projection
to the original model is an isomorphism onto an open subset and the chain
is specified by signs. All this uses finitely many algebraic coefficients.
Removing the divisor before lifting the chain again loses only null sets.
The closure of the lifted chain is compact.

Here absolute convergence is essential. At any point in the real closure
of the lifted chain, in a sufficiently small real coordinate box the
chain off the divisor contains a full open orthant. Indeed the sign
conditions there are signs of monomials times units. In the same
coordinates the pulled-back form is
\[
       v(x)\prod_{i=1}^r x_i^{e_i}\,dx_1\wedge\cdots\wedge dx_d
\]
with \(v\) a nonvanishing unit and \(e_i\) integers. One negative exponent
would make the absolute integral on the orthant infinite. Hence the
closure avoids the pole divisor, including over infinity. We can delete
that divisor from the variety. The remaining boundary divisor is strict
normal crossings and the form is regular and of top degree.

Triangulate the closure compatibly with the boundary and the oriented
pieces. The oriented top simplices sum to a relative chain since interior
faces cancel. The form restricts to zero on every boundary stratum, so
it gives a relative de Rham class. Integration is its comparison pairing
with the chain, by the semialgebraic Stokes and comparison theorems
\cite[Proposition 6.1 and Theorem 7.5]{Huber} applied also on the smooth
intersections of components. The result is in \(\ab_d\), since the graph
and its resolution both have dimension \(d\). Real and imaginary parts
give the assertion for complex functions.

\smallskip\noindent
\emph{From volume to integral.}
For a finite-volume set in \(\R^d\times\R\), a cylindrical decomposition
writes its vertical fibers as finitely many intervals and points with
semialgebraic endpoints, allowing infinite endpoints. The locus of fibers
of infinite length is null by Tonelli's theorem. Setting the length there
to zero gives an integrable semialgebraic function on \(\R^d\). The
preceding argument puts its integral in \(\ab_d\).

\smallskip\noindent
\emph{From an arbitrary comparison entry to compact volumes.}
There is a small issue when the cohomological degree exceeds \(d\).
A de Rham class in high degree can still be computed using forms of
degree at most \(d\). We detail how to keep this bound in the integrals.

Cover \(X\) by finitely many affine opens over a number field. All
finite intersections are affine since \(X\) is separated. For the pair
use the alternating complex starting with \(X\), followed by the disjoint
unions of single components of \(D\), double intersections, and so on.
This computes relative cohomology, as is seen on Betti stalks by the
augmented simplex on the components through a point. Use the restricted
affine covers on these closed intersections. The resulting \v Cech
complex of differential forms computes relative algebraic de Rham
cohomology. An entry of a representative in total degree \(j\), in
cover degree \(p\) and component degree \(q\) (with \(q=0\) for \(X\)),
is a regular form of degree \(r=j-p-q\) on a smooth affine variety.
Only \(0\leq r\leq d\) occurs.

We can pair this complex term by term with rational chains consisting
of smooth semialgebraic simplices defined over \(\ra\). Here are details
of this choice. On any smooth affine piece, use a closed affine embedding
and regard the complex points as a closed smooth real submanifold of
Euclidean space. Near it the nearest-point map is a smooth retraction
by the tubular neighborhood theorem. Its graph on the locus of unique
nearest points is semialgebraic over \(\ra\) by quantifier elimination.
For a finite collection of continuous singular simplices and their faces,
subdivide uniformly until linear interpolation with sufficiently close
real algebraic vertex values stays inside the tubular neighborhood.
Choose the same approximations on common faces and compose with the
retraction. Compactness of the images makes one tolerance sufficient.
Straight-line interpolation followed by retraction gives the homotopies.
This proves surjectivity on homology. For injectivity apply the same
construction to a bounding chain. On its original smooth semialgebraic
boundary the homotopies are themselves smooth semialgebraic on each
subsimplex over \(\ra\). The subdivision and prism identities therefore
give a bounding chain in the smaller complex. This argument uses only
standard simplices and rational subdivisions.

The inclusions of these chain complexes are natural for the algebraic
maps in the diagram, even though the chosen approximations need not be.
They are termwise quasi-isomorphisms, hence so are the maps of total
complexes by the finite filtrations. On the Betti side the cover complex
computes singular homology by subdivision for open covers, and the
closed component complex computes the relative group by compatible
triangulation. Integration on each piece realizes the usual comparison
by the affine algebraic de Rham theorem and Stokes' formula, compatibly
with every restriction. A rational cycle in the dual chain diagram
therefore evaluates the entry by a finite signed sum of integrals of
\(r\)-forms on \(r\)-simplices.

In affine simplex coordinates the real and imaginary parts of each
pullback have bounded semialgebraic coefficients over \(\ra\).
Derivatives remain semialgebraic by the limit definition. The positive
and negative parts give compact subgraphs of dimension at most \(r+1\),
where we include the base and take volume in \(\R^{r+1}\).
For \(r=0\) use intervals. Multiplication by a unit cube pads to
dimension \(d+1\) without changing volume. This gives the reverse
inclusion.
\end{proof}

\section{The period orbit theorem and Hodge--Tate weights}\label{sec:input}

A comparison matrix is a point with complex coordinates. For the
arithmetic argument we need many other points on which every algebraic
relation at that point continues to hold.

\paragraph{OpenAI's period orbit bound \cite[Theorem 7.3 and \S8.1]{OA}.}
Let \(U\) be a compatibly presented system at a number field point.
Identify its dyadic realization with
\(U_B\otimes\Q_2\) by the Betti--\'etale comparison. The identity component
of the Zariski closure of the dyadic Galois image is the scalar extension
of a group \(G\subset\mathrm{GL}(U_B)\) defined over \(\Q\). Then
\[
       P(M_U)=0\quad\Longrightarrow\quad
       P(gM_U)=0\quad(g\in G(\C))
       \tag{O}\label{eq:orbit}
\]
for every polynomial \(P\) in the matrix entries over \(\qb\).
We use both conclusions of the theorem. The rational structure
on \(G\) lets us transfer Lie algebra calculations from the dyadic
realization to the complex one. Formula~\eq{eq:orbit} then turns
those calculations into restrictions on numerical relations.

Here we take finite direct sums, so \(g\) acts simultaneously on all
summands. Choose a common number field inside \(\C\) for the given
embeddings, using conjugate varieties when needed. Passing to a further
finite extension preserves the connected algebraic group because a
finite-index subgroup has the same identity component of its closure.
We can therefore arrange that the arithmetic image lies in this
component and is Zariski dense in it. A decomposition into rational
summands respected by the arithmetic action defines a block decomposition
of \(G\) over \(\Q\), by the faithful extension to \(\Q_2\).

\subsection{Checking the presentations}

The starting objects allowed in \cite[\S8.1]{OA} include Tate objects
and the cohomology of smooth quasi-projective varieties. Finite sums,
tensor products and subquotients are allowed with compatible Betti,
algebraic de Rham and arithmetic dyadic presentations. At a point the
Betti subspaces must be sub-Hodge structures and all corresponding maps
must be supplied in the three realizations. In particular algebraic
correspondences on smooth projective varieties give compatible maps.
For a pair \((X,D)\) we need to recover relative cohomology from
these starting objects, even where several components of the
boundary meet.

\begin{lemma}\label{lem:suspend}
Every block defining \(\ab_d\) has a compatible presentation.
\end{lemma}
\begin{proof}
If \(D\) is empty there is nothing to prove. For a nonempty
boundary we use the construction of Long and Le Blanc
\cite[\S8.1]{LL}. Its purpose is to realize \(H^j(X,D)\), up to
a Tate twist, as a direct summand of the ordinary cohomology of
a smooth variety.

First suppose \(D\) has one smooth component, locally given by
\(x=0\). Add two coordinates satisfying \(uv=x\). Away from \(D\)
the fiber is \(\G_m\), parametrized by \(u\). Over \(D\) the
fiber is the union of the two coordinate axes, which is
contractible. Thus the class in \(H^1(\G_m)\) dual to a loop
around zero disappears precisely on the boundary. Resetting
\((u,v)\) to \((1,x)\) selects a point in each fiber. Subtracting
the pullback of this retraction from the identity removes the
constant classes on the fibers and retains the loop class away
from \(D\). We do this once for each component.

Write \(D=\bigcup_{i=1}^b D_i\) with smooth components
and let \(s_i\) be the canonical section of \(\mathcal O_X(D_i)\).
Over \(X\) form \(R\) by the equations
\[
     u_i v_i=s_i,\qquad
     u_i\in\A^1,\quad v_i\in\mathcal O_X(D_i).
\]
Locally each vanishing \(s_i\) is a different coordinate, so
the equations eliminate these coordinates and \(R\) is smooth. It is quasi-projective since it is closed in a vector bundle
over \(X\). Let \(R_D\) be the preimage of \(D\), and \(R^\circ\) the
open where all \(u_i\) are nonzero. Resetting \((u_i,v_i)\) to
\((1,s_i)\) gives commuting retractions \(r_i\). Put
\(e=\prod_i(1-r_i^*)\). There are natural isomorphisms
\[
 eH^{j+b}(R)\ \longleftarrow\ eH^{j+b}(R,R_D)\
 \longrightarrow\ eH^{j+b}(R^\circ,R_D\cap R^\circ)
 \ \simeq\ H^j(X,D)(-b).
\]
For the first arrow use the closed cover of \(R_D\) by the inverse
images of the \(D_i\). On each nonempty intersection one factor
\(u_iv_i=0\) contracts along its two axes to the origin and then
to \((1,0)\). Thus \(e\) kills every term of the first cohomology
page for the cover and, by idempotence, the abutment.
For the second arrow compare relative direct images on \(X(\C)\).
The map is an isomorphism off \(D\). Above a small coordinate polydisk
about a point of \(D\), scale both variables of every vanishing branch
by \(t\in[0,1]\) and its base coordinate by \(t^2\). Keep the other
\(u_i\) fixed and solve for \(v_i\). At \(t=0\) the pair maps into its
boundary. On the open \(R^\circ\) use the same base contraction keeping
all \(u_i\) fixed. Hence the relative stalks on \(D\) vanish on both
sides. Finally \(R^\circ=X\times\G_m^b\) and \(e\) selects \(H^1\)
from each torus factor. These maps and the external product are
algebraic, so Betti comparison gives the same isomorphisms in the
other realizations. Undo the Tate twist. In \eq{eq:orbit} we use the
resulting summand itself, with its original weights.
\end{proof}

\subsection{A bound independent of cohomological degree}

Use the Hodge--Tate convention in which \(\Q_2(-1)\) has weight \(1\).
At a place above \(2\), weights of a de Rham representation are the
indices of the nonzero graded pieces of its filtered de Rham realization.
They add on tensor products and change sign on duals. In particular
endomorphism weights are differences. We use the exactness of these
weights on subquotients. After extension to \(\overline{\Q}_2\) all
the data in a finite calculation use a finite coefficient extension
with trivial Galois action.

\begin{lemma}\label{lem:width}
If \(W=H^j(X,D)\) occurs in \(\ab_d\), its dyadic weights lie in
\([0,d]\). The weights of \(\End W\) lie in \([-d,d]\).
\end{lemma}
\begin{proof}
For smooth projective varieties apply the filtered comparison theorem
\cite[Theorem 3.6]{Bei}. Forms on a variety of dimension \(d\) have
degree at most \(d\). For a smooth open variety take a smooth projective
compactification with strict normal crossings boundary. In the Gysin
spectral sequence a codimension-\(a\) intersection contributes cohomology
of a variety of dimension at most \(d-a\), twisted by \((-a)\).
Its weights lie in \([a,d]\). This spectral sequence follows by
localization and purity for the intersections. For the relative group
use the alternating complex of the components of \(D\) and their
intersections, starting with \(X\). There is no Tate twist in this
complex. Every constituent thus satisfies the bound. The relative
group itself is de Rham by Lemma~\ref{lem:suspend} and comparison for
smooth varieties. The assertion on endomorphisms follows.
\end{proof}

\section{Linear obstructions and the conjecture on powers of \texorpdfstring{\(\pi\)}{pi}}

The first application of the orbit bound involves only one row of a
matrix. It is useful even when no algebraic independence is in question.

\begin{lemma}\label{lem:linear}
Let \(T\) be a compatible system with absolutely
irreducible action of its connected dyadic algebraic group.
Suppose a nonzero entry of \(M_T\), in the allowed bases, belongs to
\(\ab_d\). Then all Hodge--Tate weights of \(T\) lie in \([0,d]\).
\end{lemma}
\begin{proof}
Write the entry as a finite algebraic linear combination of entries
from \(W=\bigoplus W_i\) in the definition of \(\ab_d\). Apply
\eq{eq:orbit} to \(T\oplus W\). As functions on \(G_\C\), we obtain
\[
       \ell(g_T v)=\sum_j \ell_j(g_W v_j),
\]
where \(v\) is a column of \(M_T\), the \(v_j\) are columns of \(M_W\),
and the rows on the right absorb the scalar coefficients. The function
is nonzero at the identity. Under right translation \(f(g)\mapsto f(gh)\),
a matrix coefficient with fixed row varies by \(v\mapsto hv\). Thus the
span of the translates on the left is a copy of \(T_\C\), by simplicity.
On the right it is a subquotient of a finite direct sum of \(W_\C\).

For clarity, absolute simplicity transfers from the dyadic side since the
projection of the joint group to the group of \(T\) is surjective and
the groups are defined over \(\Q\). The subquotient assertion also transfers
back. Nested invariant subspaces and an equivariant isomorphism of the
quotient with \(T\) are finite systems of algebraic conditions over
\(\Q\) on matrix charts, with rank conditions. Equivariance can be tested
on the Lie algebra since \(G\) is connected in characteristic zero.
Existence over \(\C\) implies existence over \(\qb\), hence over
\(\overline{\Q}_2\). Restrict to the arithmetic group and a decomposition
group at \(2\). Lemma~\ref{lem:width} now gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pi}]
For \(T=\Q(-n)\) the matrix entry is \((2\pi i)^n\) and its weight
is \(n\). Lemma~\ref{lem:linear} excludes \(\pi^n\) from \(\ab_{n-1}\),
which by Proposition~\ref{prop:vols} contains every volume in dimension
at most \(n\). For the other inequality take \(0\leq x_j\leq1\) and
\[
                0\leq z\prod_{j=1}^n (1+x_j^2)\leq4^n .
\]
This compact region has volume
\((\int_0^1 4\,dx/(1+x^2))^n=\pi^n\).
\end{proof}

\section{Keeping all lower periods fixed}\label{sec:kernel}

A product of ten curve periods comes from a tensor product whose weights
can range from zero to ten. Thus a bound on the weights of the product
cannot distinguish it from a period of a tenfold. Instead, include the
ten curve matrices separately and ask which motions fix every one.
Their infinitesimal actions sit inside a \emph{direct sum} of endomorphism
spaces, where the uniform weight bound survives.

\subsection{Iterated integrals}

A path integral of length \(r\) can require a product of \(r\) curves in its
geometric presentation. Its special feature for us is how little action
remains after the original curve cohomology is fixed.

\begin{lemma}\label{lem:paths}
Any finite list from \(\mc\) belongs to the field generated by entries
of finitely many compatible matrices \(M_A\). After adjoining finitely
many curve cohomology blocks \(H^0(C),H^1(C)\), the kernel of the action
on these curve blocks acts unipotently on the dyadic path blocks \(A\).
\end{lemma}
\begin{proof}
Work on a connected curve \(C\) and first take distinct endpoints
\(a,b\). We use Beilinson's relative cohomology model for paths
as described by Deligne and Goncharov
\cite[\S3.3, Proposition~3.4 and \S3.11]{DG}, ordering the variables
along the path as in \cite[\S3.3]{Odd}. In \(C^r\) take the union
\(D\) of the faces
\[
        x_1=a,\qquad x_1=x_2,\quad\ldots,\quad x_{r-1}=x_r,
        \qquad x_r=b .
\]
All faces cannot meet. Each proper subset identifies disjoint runs of
variables, with at most one prescribed value per run. In local coordinates
the constraints are independent. This gives a strict normal crossings
divisor and each nonempty intersection is a product of copies of \(C\)
or a point. The product form
\(\bigwedge_{i=1}^r\operatorname{pr}_i^*\omega_i\) is of top degree and
vanishes on the faces. Pair it with the image of the ordered simplex
under \(\gamma^r\). This gives the required integral in \(H^r(C^r,D)\).
If the path is closed, choose a path \(\delta\) from its base point to
another algebraic point. Write the loop up to backtracking as the product
of the original loop followed by \(\delta\), then \(\delta^{-1}\).
Decomposing the ordered simplex at a concatenation gives the sum over
all cuts of the word. Reversal reverses the word with sign \((-1)^r\),
so the backtracking terms cancel (equivalently the two path series
are inverse). Thus distinct endpoints suffice.

The relative complex of intersections gives a Galois-stable filtration
whose graded pieces are subquotients of sums of tensor products of
\(H^0(C)\) and \(H^1(C)\), by K\"unneth and affineness. Include the
ambient product as well. The assertion passes to the joint Zariski
closure since preservation of a filtration and equivariance of its
graded maps are algebraic conditions. Indeed the tensor actions are
polynomial in the curve actions, so their induced actions on the
subquotients still agree with the graded actions on the closure.
No comparison matrix for an auxiliary subquotient is needed.
The kernel fixing the curve
blocks acts trivially on every graded piece and hence by upper
unitriangular matrices in adapted bases.
\end{proof}

\subsection{The arithmetic kernel}

Let \(T\) be a finite direct sum of high-dimensional cohomology blocks,
or compatible summands of such blocks. In its dyadic realization take
two-dimensional subquotients \(V_1,\ldots,V_m\) over \(\overline{\Q}_2\).
They are only used to test the dimension of a group. We require
\begin{enumerate}
\item the connected joint projective image on the \(V_i\) to be
\(\PGL^m\),
\item the difference between the two Hodge--Tate weights of each \(V_i\)
in absolute value to exceed \(d\).
\end{enumerate}
Here and below products of groups denote direct products. We use the
same place above \(2\) for all representations.

\begin{lemma}\label{lem:joint}
Fix \(d\geq1\). Take a finite sum
\(W=\bigoplus_j W_j\) of cohomology groups of pairs in the definition
of \(\ab_d\). Adjoin a finite sum \(A\) of path blocks as in
Lemma~\ref{lem:paths} and include the requisite curve blocks in \(W\). Let \(G\) be the group for \(T\oplus W\oplus A\).
Then
\[
 K=\ker\big(G\longrightarrow\mathrm{GL}(W_B)\times
                  \mathrm{GL}(A_B)\big)
 \qquad\text{satisfies}\qquad \dim K\geq3m .
\]
If \(T\) is itself a rational rank-two block with \(V_1=T_{\et}\)
after scalar extension, the action of \(K_\C\) on \(T_\C\) contains
\(\SL(\C)\).
\end{lemma}

\begin{proof}
Work first over \(\overline{\Q}_2\). Put
\(\mathfrak h=\Lie G\), and let \(\mathfrak n\) be the kernel of the
action of \(\mathfrak h\) on \(W\) alone. We pass from
\(\mathfrak h\) to \(\mathfrak n\) and then to \(\Lie K\).
First we fix the lower cohomology \(W\). The missing adjoint
weights force every projective factor to survive this step.
Then we also fix the path blocks \(A\). Here it is solvability
that prevents us from losing any of those factors.

The projected image of \(\mathfrak h\) in \(\bigoplus_i\sll\) is
the whole sum by the first condition and separability in
characteristic zero. We identify \(\mathfrak{pgl}_2\) with
traceless endomorphisms by subtracting
half the trace times the identity. This identification respects
conjugation.

The image of \(\mathfrak n\) is an ideal of the sum of simple Lie
algebras. Such an ideal is the sum of a subset of the factors, as is
seen by bracketing with each factor separately. If it misses factor
\(i\), the surjection onto this factor descends to a surjection
\[
      \mathfrak h/\mathfrak n \longrightarrow \Ad V_i,\qquad
      \mathfrak h/\mathfrak n\ \subseteq\ \bigoplus_j\End W_j .
\]
These are maps of arithmetic representations under conjugation.
In particular they are maps for the local group at \(2\).
The source has weights in \([-d,d]\) by Lemma~\ref{lem:width},
whereas the target has a weight outside this interval by the second
condition. This contradiction shows that the entire sum survives.

Now \(\mathfrak n/\Lie K\) embeds in a strictly upper triangular Lie
algebra by Lemma~\ref{lem:paths}. It is solvable. The quotient of the
projected image of \(\mathfrak n\) by the image of \(\Lie K\) would
therefore be solvable too. A direct sum of copies of \(\sll\) is perfect,
so that quotient is zero. This proves the dimension bound, which
transfers to \(\C\) since \(K\) is defined over \(\Q\).

In the rank-two case the commutator of the image Lie algebra lies in
\(\sll\) and maps onto \(\mathfrak{pgl}_2\), hence is all of \(\sll\).
This inclusion is defined over \(\Q\) in the rational block.
Over \(\C\) the intersection of the image with \(\SL\) has the full Lie
algebra of the connected group \(\SL\), so contains it.
\end{proof}

\subsection{From finite matrices to an infinite coefficient field}

\begin{prop}\label{prop:orbit}
Under the two conditions of Lemma~\ref{lem:joint}, one has
\[
                \trdeg_{\F_d}\F_d(M_T)\geq3m .
\]
For a single rational rank-two block as in that lemma, the two
entries of any column are algebraically independent over \(\F_d\).
\end{prop}
\begin{proof}
First work over the field \(E=\qb(M_W,M_A)\) of a fixed finite
collection as above. A polynomial over \(E\) vanishing at \(M_T\)
can be cleared of denominators in the lower entries, using denominators
nonzero at their actual values. Apply \eq{eq:orbit} to the resulting
polynomial and restrict to \(K_\C\). The coefficients keep their
original values. Thus the original polynomial vanishes on
\[
                      \{g_T M_T:g\in K(\C)\}.
\]
The stabilizer in \(K\) is trivial because \(M_T\) is invertible and
the other blocks are fixed. This orbit has dimension \(\dim K\).
The ideal of relations over \(E\) defines a variety of dimension
\(\trdeg_E E(M_T)\), unchanged by extension of scalars to \(\C\).
It contains the orbit, proving the bound. In the rank-two case the
orbit of any column contains every nonzero vector of \(\C^2\).
A polynomial in its two entries must therefore vanish identically.

Now set \(E_0=\qb(\ab_d,\mc)\).
By Lemma~\ref{lem:paths}, every finite subset of \(E_0\)
is contained in some such \(E\), which may also contain extra entries.
If the bound failed over \(E_0\), choose one nonzero dependence for
each \(3m\)-element subset of the finite list of entries of \(M_T\).
All coefficients would fit in a single \(E\), a contradiction.
For a column only one dependence is needed. Algebraic extension from
\(E_0\) to \(\F_d\) preserves transcendence degree.
\end{proof}

\section{New forms at distinct primes}\label{sec:forms}

We now supply the high-dimensional blocks. We want each to contribute
a two-dimensional constituent with a large gap between its weights.
We also need a way to move each constituent independently of the other
selected ones.

\paragraph{Modular realizations.}
For a normalized cuspidal newform \(f\) of weight \(k\geq3\), Scholl
\cite[Theorems 1.2.1 and 1.2.4, \S4.2.0]{Scholl} constructs its motive
with coefficients in the Hecke field from degree \(k-1\) of a smooth
projective desingularization of a \((k-2)\)-fold fiber power of the
universal elliptic curve at full level. The variety has dimension \(k-1\).
The construction uses the alternating projector, level invariants
and Hecke correspondences. One may pass to a fine auxiliary level.
At each coefficient embedding into \(\overline{\Q}_2\) the resulting
two-dimensional representation has Hodge--Tate weights \(0,k-1\)
in the cohomological convention.

To see the weight assertion, the top filtered line is the newform line
in \cite[\S4.2.0]{Scholl}. The Hodge decomposition of parabolic
cohomology is the holomorphic cusp space and its complex conjugate
by Eichler--Shimura, of types \((k-1,0),(0,k-1)\).
Each conjugate newform has the same description. Equivalently, on
the rational sum only these two indices occur, and the determinant
on a two-dimensional factor is a finite character times the
\((1-k)\)-th power of the cyclotomic character. Its Hodge--Tate
weight \(k-1\) forces one of each. Here filtered comparison for the
smooth projective variety works also at \(2\), regardless of level.
The cyclotomic convention agrees with \cite[Remark 2.1.2]{Loeffler}.

For a non-CM form the connected dyadic projective image on a chosen
factor is \(\PGL\). Indeed, Loeffler \cite[Theorems 2.2.2 and 2.3.1]{Loeffler}
gives openness on a finite-index subgroup in the group defined by the
inner twists and the determinant condition. Over \(\overline{\Q}_2\)
the quaternion algebra splits and the derived group projects onto
\(\SL\) in the chosen coefficient embedding. Openness at \(2\)
gives the full Lie algebra of this image. This uses the adelic
open-image theorem, since a statement at almost all primes alone
would leave the prime \(2\) in doubt.

\begin{lemma}\label{lem:forms}
For every fixed \(k\geq3\) and every \(m\geq1\) there are \(m\) newforms
of weight \(k\) whose chosen dyadic factors have connected joint
projective image \(\PGL^m\). The conclusion holds upon restriction
to any finite extension of \(\Q\).
\end{lemma}
\begin{proof}
For each of \(m\) distinct sufficiently large odd primes \(p\), choose
a newform of level \(p\) and trivial character for \(k\) even.
For \(k\) odd take level \(4p\) and the character induced by
\(\chi_{-4}\), the nontrivial character modulo four.
Ross \cite[Theorem 1.2]{Ross} proves nonvanishing outside a finite list
and one exceptional family in which the character conductor \(f_0\)
is even and \(2\) exactly divides the ratio of level to \(f_0\).
Here that ratio is always the odd prime \(p\).

At its chosen \(p\) the representation has conductor exponent one
by the conductor theorem of Deligne, Langlands and Carayol, recalled in
\cite[\S4, after Theorem 4.2]{Ribet}. We use the characteristic-zero
representation. Its determinant is unramified there. The Artin conductor
is the codimension of the inertia invariants plus the nonnegative Swan
conductor. Inertia must act nontrivially and fix a line pointwise.
The determinant condition then makes its entire image unipotent.
A nonidentity unipotent has infinite projective order in characteristic
zero. This excludes CM, since a CM representation splits into characters
over a finite extension \cite[\S2.4]{Loeffler}.

Project now \emph{only} to the selected \(m\) projective factors.
All the other selected forms are unramified at \(p\). Even after any
finite extension, inertia above \(p\) therefore supplies a nonidentity
unipotent supported in this factor alone. Its powers have connected
one-parameter Zariski closure. The identity component of the joint
group projects onto each \(\PGL\) by the preceding open-image argument.
Its intersection with the single factor is normal in that factor and
contains the one-parameter subgroup, hence is the whole factor by
simplicity. Applying this at every chosen prime proves the lemma.
No claim about ramification of the lower-dimensional blocks is needed.
\end{proof}

\paragraph{The first step, from curves to surfaces.}
Take \(d=1\). The selected forms have weight three and levels \(4p\).
A curve in a putative relation could itself have bad reduction at \(p\).
The inertia argument separates the chosen forms from one another.
It is Lemma~\ref{lem:joint} that separates them from the curves. The adjoint weights are \(-2,0,2\), while the curve endomorphisms
have weights in \([-1,1]\). Thus even after \(\pi^2\) has entered
the field by multiplication, infinitely many other three-dimensional
volumes remain algebraically independent over that field.

\begin{proof}[Proof of Theorem~\ref{th:tower}]
Set \(k=d+2\) and use Lemma~\ref{lem:forms}. Take for \(T\) the sum of
the \emph{whole rational} cohomology groups in degree \(d+1\) of the
corresponding smooth projective varieties. The chosen factors can be
tested over \(\overline{\Q}_2\) on these groups. If a realization is
presented using coefficients, tensoring with the coefficient field
amounts to taking finitely many copies before projecting. This dimension estimate uses the full invertible comparison matrix,
so it requires no choice of a complex embedding corresponding to the
dyadic factor. The weight gap is \(d+1\). Proposition~\ref{prop:orbit}
therefore gives transcendence degree at least \(3m\) over \(\F_d\)
from entries already in \(\ab_{d+1}\).

By Proposition~\ref{prop:vols}, these entries are linear combinations
of compact volumes in \(\R^{d+2}\). Since \(m\) is arbitrary, the
collection of such volumes contains an infinite algebraically independent
subset over \(\F_d\). A smaller-dimensional representation of any chosen
volume would place it in \(\ab_d\subset\F_d\), after padding with a unit
cube if needed. This proves both assertions.
\end{proof}

\subsection{Individual periods and a question of Totaro}

Must a rational Hodge structure of type \((n,0,n)\) coming from
geometry have complex multiplication? Totaro \cite[p.~2]{Totaro}
pointed to the weight-three newform of level nine with coefficient
field \(E=\Q(\sqrt{-3})\). Its Galois representation was known to be
non-CM. He asked how to prove the same for its Hodge structure
without assuming the Hodge conjecture.

For each embedding of \(E\), complex multiplication would force
the top Hodge line in the corresponding Betti plane to have algebraic
slope. We prove that the slope is transcendental even over \(\F_1\),
the field obtained from areas and iterated integrals on curves by
algebraic operations.

\begin{corollary}\label{cor:line}
Let \(f\) be any non-CM newform of weight
\(k\geq3\) with coefficient field \(E\), and fix an embedding
\(\sigma:E\hookrightarrow\qb\). In the corresponding two-dimensional
realization take a nonzero algebraic generator of the top de Rham
filtered line. Write its comparison in a Betti basis over \(\qb\)
as \((u,v)\). Then \(u,v\) are algebraically independent over
\(\F_{k-2}\). In particular \(u/v\) is transcendental over this field.
The rational Hodge structure obtained by restriction of scalars from
\(E\) is not of CM type.
\end{corollary}
\begin{proof}
Use the finite tuple of Proposition~\ref{prop:orbit}, with \(d=k-2\).
As \(T\) take enough copies of the rational cohomology to realize
the coefficient extension by \(E\) in a rational basis of \(E\).
Scholl's projector and multiplication by \(E\) are then rational
matrices of correspondences, compatible in all realizations. The
arithmetic group commutes with these operators. Thus \(G\) commutes
with them as well, by density and rationality. Splitting
\(E\otimes_\Q\qb\) gives the selected Betti plane and its de Rham
counterpart over \(\qb\). In these coordinates \(u,v\) are algebraic
linear combinations of entries of \(M_T\).

Fix an embedding \(\qb\hookrightarrow\overline{\Q}_2\). The selected
plane becomes precisely the dyadic factor for the composite embedding
of \(E\), by comparison for the correspondences. In the proof of
Lemma~\ref{lem:joint} with \(m=1\), the Lie algebra of \(K\) maps onto
the projective Lie algebra on this plane. Surjectivity is a rank
condition over \(\qb\), so it holds over \(\C\). Taking commutators
as in that lemma gives \(\SL(\C)\) on this plane. The actions on the other planes may be correlated
with this one, but the claimed relation only uses the chosen plane
and the fixed coefficients. The column orbit therefore contains all
nonzero vectors. The finite-coefficient
argument of Proposition~\ref{prop:orbit} proves the independence.

If the rational Hodge structure were of CM type, its Mumford--Tate
group would be a torus. Over \(\qb\) a torus splits. The Hodge
filtration, being the filtration of a cocharacter of that torus over
\(\C\), would be a sum of character spaces and hence defined over
\(\qb\) in Betti coordinates. Intersecting its top step with the
selected plane would give a line defined over \(\qb\). Its slope
\(u/v\) would be algebraic, a contradiction.
\end{proof}

For Totaro's example we can check the non-CM hypothesis directly.
The second Fourier coefficient in the level-nine orbit
\cite{LMFDB} is \(-1-\zeta_6\) for a primitive sixth root of
unity \(\zeta_6\). The only possible nontrivial CM self-twist is by \(\chi_{-3}\),
since its conductor must divide nine \cite[\S2.2]{Loeffler}.
It would force \(a_2=0\) as \(\chi_{-3}(2)=-1\) and \(2\) is prime
to the level. Corollary~\ref{cor:line} therefore shows that the slope
of the top filtered line is transcendental over \(\F_1\). In particular,
the resulting rational Hodge structure of type \((2,0,2)\)
answers Totaro's question in the negative.

\section{The critical values of Ramanujan's form}\label{sec:examples}

Recall that \(L_s=L(\Delta,s)\) for \(1\leq s\leq11\). The key
to both parts of Theorem~\ref{th:delta} is the normalization
\[
                         A_s=\pi^{11-s}L_s .
\]
Up to nonzero algebraic factors, all eleven numbers \(A_s\) occur
in a single column of a \(2\times2\) period matrix. The odd
indices give its first entry and the even indices its second.
The independence of these entries will settle the question about
relations. The power of \(\pi\) needed to reach this column will
give the threshold for being a volume.

\subsection{Why the eleven values give two entries}

At level one Scholl's construction uses an auxiliary full level
\(N'\geq3\) and the invariants under \(\mathrm{GL}_2(\Z/N'\Z)\)
\cite[\S4.2.0]{Scholl}. Apply the rational averaging projector for this
finite group as well as the fiber projector. Since the weight-twelve
cusp space at level one is spanned by \(\Delta\), we obtain one rational
rank-two block \(V\) of \(H^{11}\). It has Hodge--Tate weights \(0,11\).
The form has no CM, since a nontrivial quadratic character of a
CM self-twist would have conductor dividing the level \(1\)
\cite[\S2.2]{Loeffler}. Thus the projective image criterion holds.

Let
\[
     \Lambda_s=(2\pi)^{-s}(s-1)!\,L(\Delta,s)
              =\int_0^\infty \Delta(iy)y^{s-1}\,dy .
\]
The integral converges at both ends by modularity and is positive.

To locate \(A_s\) in the matrix, we compare the power of \(\pi\)
in \(\Lambda_s\) with the one in the holomorphic column.
Brown's period polynomial
\cite[(6.1)--(6.3), \S6.3]{Brown} is
\begin{align*}
 \sum_{s=1}^{11}i^{11-s}\binom{10}{s-1}\Lambda_s\, y^{s-1}
  &=\omega_+ P_+(y)+i\omega_- P_-(y),\\
 P_+(y)&=\tfrac{36}{691}(y^{10}-1)+y^2-3y^4+3y^6-y^8,\\
 P_-(y)&=4y-25y^3+42y^5-25y^7+4y^9 .
\end{align*}
The two polynomials give rational Betti directions of opposite parity
in the parabolic realization. In the comparison for \(V\), the
holomorphic de Rham line has coordinates
\[
         C_+=(2\pi i)^{11}\omega_+,\qquad
         C_-=(2\pi i)^{11}i\omega_-
         \tag{1}\label{eq:holo}
\]
up to nonzero rational normalizations of the two Betti directions and
of the de Rham generator. Here the unscaled polynomial uses the twist
\(V(11)\). The comparison for the original motive restores
\((2\pi i)^{11}\), as in \cite[\S6.3]{Brown}. See also
\cite[Definition 1.5 and Theorem 1.7]{BH} for the holomorphic column
and the determinant. The parabolic summand in this description agrees
with the one above by the identification in
\cite[\S\S1.2 and 4.1]{Scholl}.

The coefficient of \(y^{s-1}\) comes from \(P_+\) when \(s\)
is odd and from \(P_-\) when \(s\) is even. For example,
\(\Lambda_{11}=36\omega_+/691\) and \(10\Lambda_{10}=4\omega_-\).
All eleven coefficients are nonzero. Since the same power of
\(\pi\) occurs in both entries of \eq{eq:holo}, we obtain
\[
 A_s=\frac{2^s}{(s-1)!}\,\pi^{11}\Lambda_s
 \ \in\
 \begin{cases}
    \qb^\times C_+ & \text{if \(s\) is odd},\\
    \qb^\times C_- & \text{if \(s\) is even}.
 \end{cases}
\]
In particular, \(L_{11}\) gives \(C_+\) and \(\pi L_{10}\) gives
\(C_-\), each up to a nonzero algebraic factor.

\smallskip\noindent
\emph{Independence of the two entries.}
All entries of the matrix lie in \(P_{11}\), by taking the projected
algebraic and Betti bases inside the full cohomology. The projective image is \(\PGL\) and the weight gap
is \(11>10\), so Proposition~\ref{prop:orbit} applies with \(d=10\). Hence \(C_+,C_-\) are algebraically
independent over \(\F_{10}\), as are \(L_{11},L_{10}\) since
\(\pi\in P_1\subseteq\F_{10}\). The same proposition gives a
lower bound of three for the transcendence degree of the full
matrix. Its determinant lies in \((2\pi i)^{11}\qb^\times\) by
\cite[Theorem 1.7]{BH}, giving the matching upper bound.

\smallskip\noindent
\emph{Relations within a parity class.}
Put \(t=11\) if \(s\) is odd and \(t=10\) if \(s\) is even.
The coefficients of \(y^{s-1}\) and \(y^{t-1}\) involve the same
period, and the powers of \(i\) differ by a sign at most. Thus
\(\Lambda_s/\Lambda_t\) is rational and, by the Mellin integral,
positive. Equivalently,
\[
       A_s=c_s A_t,\qquad L_s=c_s\pi^{s-t}L_t,\qquad c_s\in\Q_{>0}.
\]
Every \(L_s\) therefore belongs to the field generated by periods
in dimensions at most eleven, even before taking its algebraic
closure. Each \(L_s\) is transcendental over \(\F_{10}\).
A pair of opposite parity generates the same field over \(\F_{10}\)
as \(L_{10},L_{11}\), of transcendence degree two. A pair of the
same parity is linearly dependent over \(P_1\).

In fact these nine linear relations for \(1\leq s\leq9\) generate
all polynomial relations over \(\F_{10}\). Modulo the ideal they
generate, substitution eliminates the first nine variables and
leaves a polynomial in the last two. If it vanishes at
\(L_{10},L_{11}\), it is identically zero.

\subsection{An obstruction to being an effective period}

The field \(\F_{10}\) contains \(\pi\) and its inverse, so the
powers of \(\pi\) played no role in the independence test.
For a single volume, each power matters.

Consider the two volumes from the introduction. Up to algebraic
factors, \(L_{11}\) and \(\pi L_{10}\) are entries of the
comparison for \(V\), with weights \(0,11\). Dividing the second
by \(\pi\) lowers both weights by one. The weight \(10\) is
allowed in \(\ab_{10}\), but the weight \(-1\) is forbidden in
\(\ab_d\) for \emph{every} \(d\).

For the general calculation, put \(b=s+a\) and write
\[
                        \pi^a L_s=\pi^{b-11} A_s .
\]
Each \(A_s\) is a nonzero algebraic multiple of an entry of the
comparison for \(V\). A Tate twist by \(t\)
multiplies a comparison entry by \((2\pi i)^{-t}\) and subtracts
\(t\) from each weight. Hence \(\pi^a L_s\) comes, up to a nonzero
algebraic factor, from \(V(11-b)\), with weights
\[
                            b-11,\qquad b .
\]
The connected action stays absolutely irreducible under twisting.
If \(b<11\), Lemma~\ref{lem:linear} rules out membership in \(\ab_d\)
for every \(d\). Proposition~\ref{prop:vols} thus rules out any effective
period representation. If \(b\geq11\), the same lemma rules out membership
in \(\ab_{b-1}\) and hence every volume in dimension at most \(b\).

\subsection{A compact region in twelve coordinates}

It remains to realize each \(A_s\) as the volume of a compact
set in twelve coordinates. Each further factor of \(\pi\) will
cost just one more coordinate, as in Theorem~\ref{th:pi}.
We track the constants in the elliptic substitution of Kontsevich
and Zagier \cite[pp.~23--24 of the preprint]{KZ}.
Use the parameter convention
\[
 K(t)=\int_0^1\frac{dx}{\sqrt{(1-x^2)(1-tx^2)}},\qquad
 I_s=\int_0^1 t(1-t) K(1-t)^{s-1}K(t)^{11-s}\,dt .
\]
For \(t=\lambda(iy)\), Jacobi's identities give
\[
 y=\frac{K(1-t)}{K(t)},\qquad
 \Delta(iy)=\frac{t^2(1-t)^2}{256}
                     \left(\frac{2K(t)}{\pi}\right)^{12},
 \qquad
 \frac{dy}{dt}=-\frac{\pi}{4t(1-t)K(t)^2}.
\]
For the middle identity use
\(2\eta^3=\theta_2\theta_3\theta_4\),
\(\theta_3^2=2K(t)/\pi\),
\(\theta_2^4=t\theta_3^4\), \(\theta_4^4=(1-t)\theta_3^4\)
and \(\Delta=\eta^{24}\), with theta constants at \(iy\)
and theta nome \(e^{-\pi y}\) \cite[\S\S20.4, 20.7, 20.9, 23.15, 23.17]{DLMF}.
The last identity follows by differentiating the ratio and applying
Legendre's relation \cite[\S\S19.4, 19.7, 20.9, 23.15]{DLMF}.
The limits \(y=0,\infty\) correspond to \(t=1,0\).
Multiplication gives the following normalization.\footnote{With
\(\Omega_2=2K(t)\) and \(\Omega_1=2iK(1-t)\) in the conventions
of \cite[(8), pp.~10, 13 and 24]{KZ}, the right side printed for
\(L^*(\Delta,s)\) on p.~24 of the linked preprint is
\(2^{10}I_s/\pi^{11}\). It must be divided by \(256\).
Indeed \(\lambda^2(1-\lambda)^2\theta_3^{24}=256\Delta\).
The factor \(256\) is already visible in the leading terms
\(\lambda=16q^{1/2}+O(q)\), \(\theta_3=1+O(q^{1/2})\) and
\(\Delta=q+O(q^2)\), where \(q=e^{2\pi iz}\).}
\[
       \Lambda_s=\frac{4}{\pi^{11}}I_s,\qquad
       I_s=\frac{(s-1)!}{2^{s+2}}\pi^{11-s} L(\Delta,s)
          =\frac{(s-1)!}{2^{s+2}} A_s .
       \tag{2}\label{eq:volume}
\]

Expanding the ten elliptic factors in \(I_s\) gives an integral
over the unit cube in eleven variables. Its subgraph is unbounded
because the integrand in each \(K(v)\) is singular at \(x=1\).
To bound the height uniformly in \(s\), try \(x=1-u^m\) with
an integer \(m\geq2\). The density in \(K(v)\) becomes
\[
 H_m(v,u)=\frac{m u^{m/2-1}}
 {\sqrt{(2-u^m)(1-v(1-u^m)^2)}}\leq m(1-v)^{-1/m}.
\]
Indeed, for \(0<u,v<1\) the second factor under the square root
is at least \(B=\max(1-v,u^m)\) and \(u^{m/2-1}\leq B^{1/2-1/m}\).

At \(s=1\) or \(s=11\) all ten elliptic factors can be singular
at the same endpoint of the \(t\)-interval. Taking \(m=10\)
lets the single factor \(t(1-t)\) compensate for all ten.
Put \(v_j=1-t\) for \(j<s\) and \(v_j=t\) otherwise. Then
\[
 t(1-t)\prod_{j=1}^{10} H_{10}(v_j,u_j)
 \leq 10^{10}t^{1-(s-1)/10}(1-t)^{1-(11-s)/10}\leq10^{10}.
\]

Explicitly take \(0\leq t,u_1,\ldots,u_{10}\leq1\),
\(0\leq z\leq10^{10}\) and impose the single additional inequality
\[
 z^2\prod_{j=1}^{10}(2-u_j^{10})\big(1-v_j(1-u_j^{10})^2\big)
 \ \leq\ 10^{20}t^2(1-t)^2\prod_{j=1}^{10}u_j^8 .
 \tag{3}\label{eq:solid}
\]
The height over the open cube is exactly
\(t(1-t)\prod_j H_{10}(v_j,u_j)\). The boundary of the base is null
and the height is bounded there as well. Thus \eq{eq:solid} has
volume \(I_s\). In particular, dilating its last coordinate by
\(8192/10!\) when \(s=11\) gives \(L(\Delta,11)\).

For \(b\geq11\), put \(h=b-11\). Add \(h\) coordinates \(w_i\)
in \([0,1]\), multiply the height by
\[
              \frac{2^{s+2}}{(s-1)!}
              \prod_{i=1}^{h}\frac4{1+w_i^2},
\]
and enlarge the height cap by the corresponding maximum. Equivalently
substitute \(z\) divided by this positive multiplier for the old \(z\)
in both height constraints. All denominators can be cleared and the
region remains compact. Its volume by \eq{eq:volume} is
\(\pi^{a} L(\Delta,s)\), in \(12+h=b+1\) coordinates. This completes
the proof of Theorem~\ref{th:delta}.

\paragraph{Verification.}
An independent AI audit of the 18-page draft of 13 December 2026
examined the mathematics and exposition and found no internal proof
gap. It checked the application of \cite[Theorem~7.3]{OA} and took
that theorem as an external input. The extension of Theorem~\ref{th:delta}
from \(L_{10},L_{11}\) to all eleven critical values came after
that audit. OpenAI's
\href{https://github.com/openai/math/blob/main/lean/docs/382.md#scope}{Lean scope statement}
excludes the period orbit theorem from the statements checked by
Comparator.

From the project directory, run \texttt{python3 checks/normalizations.py}
for a numerical check of the integrals and period polynomial.
The independent check \texttt{python3 checks/interval\_check.py}
gives overlapping enclosures for the two sides of \eq{eq:volume}
at all eleven indices, with combined relative width below
\(10^{-65}\). These calculations test the normalizations.

\end{document}